\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Fisher zeros near criticality in random-cluster squares},pdfauthor={Yan Ru Pei},pdfkeywords={Fisher zeros, random-cluster model, finite-size scaling, mixing rate, characteristic length}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Fisher zeros near criticality\\in random-cluster squares}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25650021}}

\begin{document}
\maketitle

\begin{abstract}
We count the complex zeros of the random-cluster partition function on
a square of side \(n\) for each fixed \(2<q\le4\). We measure distance
from criticality in log odds. Write \(\Delta(n)\) for the increase in
the critical probability that a central bond is open when the boundary
of a square of radius \(n\) changes from free to wired. The nearest zero has distance
comparable to \(1/(n^2\Delta(n))\). From a sufficiently large multiple
of this scale up to a fixed small radius, the disk of radius \(R\)
contains a number of zeros comparable to \((n/L(-R))^2\), counting
multiplicity. Here \(L(-R)\) is the plane characteristic length
when the log odds are \(R\) below their critical value.
The bounds are uniform over all partitions of the perimeter vertices.
We control the boundary contribution to the mean number of open bonds
by centring the count in each block of side \(L\). Growth estimates at
opposite real arguments then give a lower bound on the number of zeros
by cancellation in the Poisson kernel.
\end{abstract}

\section{Fisher zeros in a square}\label{se:intro}

How many zeros of a finite partition function approach a continuous
transition, and at what distances? For the square-lattice random-cluster
model, we compare the number in a disk about criticality to the number
of squares of the corresponding characteristic length that fit in the
system. The comparison holds from the scale of the first few zeros up
to a radius independent of the system size.

\subsection*{The partition function}

Fix \(2<q\le4\). Let \(B_n=\{0,\ldots,n\}^2\), \(n\ge1\), with its
\(m_n=2n(n+1)\) nearest-neighbour bonds. Take any partition \(\xi\)
of the perimeter vertices. It may vary with \(n\), and its blocks
need not admit disjoint connections outside the square. We keep it
fixed as the parameter varies. For a set \(\omega\) of open bonds
write \(\omega_e=\mathbf 1_{\{e\in\omega\}}\), \(N=|\omega|\), and
let \(k_\xi(\omega)\) be the number of connected components, including
isolated vertices, after identifying the vertices of each block.
We retain every original bond in the count \(N\), including bonds
that become loops. The partition function is
\[
 Z_n^\xi(z)=\sum_{\omega\subseteq E(B_n)}
       \bigl(\sqrt q\,e^z\bigr)^{N}q^{k_\xi(\omega)},
       \qquad z\in\mathbb C .
\]
For real \(h\), normalization of the summands at \(z=h\) gives the
random-cluster law with expectation \(\mathbb E_{n,h}^\xi\) and
bond parameter
\[
 p(h)=\frac{\sqrt q\,e^h}{1+\sqrt q\,e^h},\qquad
 p_c=p(0)=\frac{\sqrt q}{1+\sqrt q}.
\]
Thus \(h\) is the displacement of the log odds from their critical
value \cite[Section~1.2]{duminil-copin-manolescu-2022}.
We count Fisher zeros in the full complex \(z\)-plane. Let
\(\mathcal N_n^\xi(R)\) count those in \(|z|\le R\) with multiplicity,
and let \(\rho_{n,j}^\xi\) be the \(j\)th smallest modulus, also with
multiplicity. Put \(\rho_n^\xi=\rho_{n,1}^\xi\). This convention
includes all \(2\pi i\)-translates. The disks in the main estimate
have radius less than \(\pi\).

\subsection*{Mixing rate and characteristic length}

Write \(\Lambda_d(x)=x+\{-d,\ldots,d\}^2\) with its induced bonds,
and \(\Lambda_d=\Lambda_d(0)\). For a finite graph \(G\) write
\(\phi_{G,h}^\xi\) for the analogous law at \(p(h)\). Boundary
conditions \(0\) and \(1\) leave the boundary vertices separate and
identify them all, respectively. For the edge \(e\) from \(0\) to
\((1,0)\) put
\[
 \Delta_h(d)=\phi^1_{\Lambda_d,h}[\omega_e]
                   -\phi^0_{\Lambda_d,h}[\omega_e],
 \qquad \Delta(d)=\Delta_0(d),\qquad g(d)=d^2\Delta(d).
\]
In particular \(g(n)\) uses a box of \emph{radius} \(n\), while
\(B_n\) has \emph{side} \(n\).

Let \(\phi_h\) denote the plane law at \(p(h)\) and \(\mathcal C_d\)
the event of a left-to-right open crossing inside \(\Lambda_d\).
Use one sufficiently small fixed cutoff \(\delta>0\) as in
\cite[Definitions~1.2 and~1.5]{duminil-copin-manolescu-2022}, taking
\(\phi_0(\mathcal C_d)\in[2\delta,1-2\delta]\) for every \(d\).
The characteristic length is the first exit scale
\[
 L(h)=\inf\{d\in\mathbb Z_{\ge1}:
       \phi_h(\mathcal C_d)\notin[\delta,1-\delta]\},
 \qquad \inf\varnothing=\infty .
\]
In particular \(L(0)=\infty\). For \(r>0\) put
\[
 \ell(r)=L(-r),\qquad \mathcal B_n(r)=\left(\frac{n}{\ell(r)}\right)^2 .
\]
Section~\ref{se:input} shows that \(L(r)\asymp L(-r)\) and
\(r g(\ell(r))\asymp1\) for small \(r>0\). Throughout,
\(f\asymp g\) means \(cg\le f\le Cg\) with positive constants
depending only on \(q\) and the cutoff, unless indicated otherwise.

\begin{theorem}\label{th:count}
For each fixed \(2<q\le4\) there exist \(A>0\), \(0<r_0<\pi\)
and \(c,C>0\) such that for all \(n\ge1\) and all perimeter
partitions \(\xi\),
\begin{equation}\label{eq:count}
 c\left(\frac{n}{L(-R)}\right)^2
 \le \mathcal N_n^\xi(R)
 \le C\left(\frac{n}{L(-R)}\right)^2
 \qquad\left(\frac{A}{g(n)}\le R\le r_0\right).
\end{equation}
\end{theorem}

\begin{corollary}\label{co:indices}
For each sufficiently large fixed \(D\), uniformly in \(n,\xi\),
\[
 \mathcal N_n^\xi(R)-\mathcal N_n^\xi(R/D)
 \asymp \mathcal B_n(R)
 \qquad\left(\frac{A}{g(n)}\le R/D<R\le r_0\right).
\]
For every fixed \(j\ge1\), uniformly in \(n,\xi\),
\[
 \rho_{n,j}^\xi\asymp_j \frac{1}{g(n)}.
\]
\end{corollary}

For example, at \(q=3\) the two-scale exponent in
Section~\ref{se:input} is \(4/5\). Taking the inner radius equal
to one in Proposition~\ref{pr:input}(i) at criticality gives
\(\Delta(n)=n^{-4/5+o(1)}\). Thus \(\rho_n^\xi=n^{-6/5+o(1)}\).
As \(R\downarrow0\), the relation \(R g(\ell(R))\asymp1\) gives
\(\ell(R)=R^{-5/6+o(1)}\), so
\[
 \mathcal N_n^\xi(R)=n^2 R^{5/3+o(1)}
 \qquad (R\downarrow0,\ Rg(n)\to\infty).
\]
These comparisons leave both the amplitudes and the angular
distribution of the zeros undetermined.

\subsection*{Previous estimates}

The relation between distance and index has long been studied by
finite-size scaling. Itzykson, Pearson and Zuber
\cite[Section~2]{ipz-1983} considered the first zeros and the
dependence on large indices. Janke and Kenna
\cite[Section~2]{janke-kenna-2001} related the cumulative density
of zeros on a singular line to the specific-heat exponent. In two
dimensions the corresponding scaling prediction for the number of
zeros is proportional to \(n^2 R^{2\nu}\), with \(\nu\) the
correlation-length exponent. For the three-state Potts model the
predicted \(\nu=5/6\) gives the power \(5/3\) above
\cite{den-nijs-1979,dotsenko-fateev-1984}.
Kim, Creswick, Chen and Hu \cite{kcc-2000} used the leading zero
to estimate thermal exponents for nonintegral cluster weights.
Numerical studies of the distribution for three or four states
include \cite{kim-2004,martin-zakaria-2019,wyl-2026}.
The disk in \eqref{eq:count} counts all zeros in it, with no
assumption on their location along a curve.

An upper bound on the count at each fixed scaled radius follows
already from exponential moments. Write
\[
 G_n^\xi(z)=\mathbb E_{n,0}^\xi
       \exp\!\left(z\bigl(N-\mathbb E_{n,0}^\xi N\bigr)\right),
 \qquad K_n^\xi(h)=\log G_n^\xi(h)\quad(h\in\mathbb R).
\]
The entire function \(G_n^\xi\) has the same zeros as \(Z_n^\xi\).
For \(X=(N-\mathbb E_{n,0}^\xi N)/g(n)\), the argument of
\cite[Lemma~4.3 and Proposition~5.2]{pei-2026-ac} gives
\(\sup_{n,\xi}\mathbb E_{n,0}^\xi e^{s|X|}<\infty\) for each
fixed \(s>0\). At \(q=4\) the hypothesis (H4) used there is supplied
by \cite[Theorem~1.1]{pei-2026-height}. For \(|w|\le1\),
\[
 |G_n^\xi(w/g(n))-1|\le |w|\,\mathbb E_{n,0}^\xi e^{2|X|}.
\]
This gives a zero-free disk of radius \(c/g(n)\). Jensen's formula
at radius \(2s/g(n)\) gives \(\mathcal N_n^\xi(s/g(n))\le C_s\).
Neither estimate forces even one zero at this scale. In
\eqref{eq:count} the lower bound is positive and the comparison
constants remain fixed as \(Rg(n)\) grows.

\subsection*{How the lower bound arises}

The first step is a two-sided estimate on the real axis.
Section~\ref{se:input} combines the near-critical estimates of
Duminil-Copin and Manolescu \cite{duminil-copin-manolescu-2022}
with the mixing bounds of \cite[Theorem~1]{pei-2026-torus} for
\(2<q<4\) and \cite[Theorem~1.1]{pei-2026-height} for \(q=4\).
For a different choice of inner square, Chen et al.\
\cite[p.~19, proof of (1.9)]{cdh-2026} display a two-sided estimate
at \(q=4\). We use only the lower bound for the centred square
from \cite{pei-2026-height}.

The derivative of \(K_n^\xi\) is a difference of mean bond counts.
In Section~\ref{se:real} we first estimate the plane response by
comparing many bonds to a single crossing. The main issue in a
finite square is to make the effect of the boundary smaller than
that response. When \(L=L(h)\le n\), applying relative mixing to
the centred count in each block of side \(L\) saves a factor
\((L/n)^b\), for some \(b>0\), over the bound \(Cn^2\Delta(L)\)
on the total boundary error. This yields
\(K_n^\xi(\pm r)\asymp\mathcal B_n(r)\) once \(r g(n)\) is large
enough.

Section~\ref{se:zeros} uses both signs. Averaging the Poisson
kernels at \(r\) and \(-r\) in a disk of radius \(R\) cancels the
linear term. The resulting error is of order
\((r/R)^2\mathcal B_n(R)\). The mixing estimate \eqref{eq:inputM}
makes the growth of \(\mathcal B_n\) strictly subquadratic, so this
error is small compared with \(\mathcal B_n(r)\) at a sufficiently
small fixed ratio \(r/R\). Quadratic growth alone would allow
\(G(z)=e^{z^2}\), which has no zeros. Finally we subtract Jensen
sums at two radii to bound the contribution of any one zero.

\section{Mixing and the characteristic length}\label{se:input}

We need to compare the mixing rate at two radii, even when their
ratio grows with the volume. The key bound is \eqref{eq:inputM}
below. Its exponent is strictly less than one, which will give a
subquadratic bound for the growth of \(\mathcal B_n\).

Write \(\phi_h\) for the unique plane law at \(p(h)\), with zero
magnetic field, and \(\operatorname{Cov}_h\) for covariance in this law.
For any edge \(e\) put
\[
 v(h)=\phi_h[\omega_e],\qquad
 S(h)=\sum_f\operatorname{Cov}_h(\omega_e,\omega_f).
\]
The sum counts each horizontal and vertical bond once, including
\(e\). By FKG it is well defined, possibly infinite at zero.
Lattice symmetries make both quantities independent of \(e\).
Plane duality sends the odds to \(q\) divided by the odds, and
complements both indicators. Thus
\[
 v(-h)=1-v(h),\qquad v(0)=\tfrac12,\qquad S(-h)=S(h).
\]
We use the numbering of arXiv v1 of
\cite{duminil-copin-manolescu-2022}, in particular pp.~4--5 and
Section~2.1 for these facts and the spatial Markov and comparison
properties.

Let \(\mathcal C_r\) be a left-to-right open crossing using only
bonds of \(\Lambda_r\), and put \(P_r(h)=\phi_h(\mathcal C_r)\).
For \(1\le r<R\), let \(\Delta_h(r,R)\) denote the increase in the
probability of \(\mathcal C_r\) on changing the boundary of
\(\Lambda_R\) from free to wired at \(p(h)\).
Write \(\Delta(r,R)=\Delta_0(r,R)\) and set
\(\Delta_h(r,r)=1\) by convention. We measure distances between bonds
by the sup distance of their lower or left endpoints.

\begin{proposition}\label{pr:input}
Fix \(2<q\le4\). The following estimates hold for \(h\) in a
sufficiently small fixed neighborhood of zero, with \(L=L(h)\).
Constants may depend on \(q\) and the fixed cutoff.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both mixing rates are nonincreasing in the outer radius.
For \(1\le r<R\le L\),
\[
 \Delta_h(r)\Delta_h(r,R)\asymp\Delta_h(R),\qquad
 \Delta_h(r,R)\ge c(r/R)^{2-\varepsilon}
\]
for some \(\varepsilon>0\), and
\(\Delta_h(R)\asymp\Delta(R)>0\) for \(1\le R\le L\).

\item There are \(b_0\ge2\) and \(a>0\) such that for \(r\ge1\), \(R\ge b_0r\)
and any event \(A\) on the bonds of \(\Lambda_r\),
\[
 |\mu(A)-\nu(A)|\le(r/R)^a\nu(A).
\]
Here each law at \(p(h)\) may be the plane law or the law in any
finite domain containing \(\Lambda_R\) with any boundary partition.

\item For some \(0<\gamma<1\) and every \(1\le d\le n\),
\begin{equation}\tag{M}\label{eq:inputM}
 \Delta(d)\le C(n/d)^\gamma\Delta(n).
\end{equation}
We have \(g(n)/n\to\infty\) and
\[
\begin{gathered}
 c(n/d)^{2-\gamma}\le g(n)/g(d)\le(n/d)^2,\qquad
 \Delta(n)\le C(d/n)^a\Delta(d),\\
 \sum_{j=1}^n\Delta(j)\le Cn\Delta(n),\qquad
 \sum_{j=1}^n j\Delta(j)^2\le Cn^2\Delta(n)^2 .
\end{gathered}
\]

\item The length is nonincreasing along either ray from zero,
tends to infinity at zero and satisfies
\[
 |h|g(L)\asymp |p(h)-p_c|g(L)\asymp1,\quad
 L\asymp\ell(|h|)\quad(h\ne0).
\]

\item For \(4\mid R\), \(R\le L\) and \(e\) in \(\Lambda_{R/2}\),
\(\operatorname{Cov}_h(\omega_e,\mathbf 1_{\mathcal C_R})\asymp\Delta(R)\).
For bonds \(e,f\) at distance \(j\ge2\) and \(h\ne0\),
\[
 0\le\operatorname{Cov}_h(\omega_e,\omega_f)
 \le C\Delta(j\wedge L)^2 e^{-cj/L}.
\]
For \(h_1<h_2\) in the stated neighborhood,
\[
 v(h_2)-v(h_1)=\int_{h_1}^{h_2}S(s)\,ds .
\]
Moreover \(S\) is continuous and \(v'=S\) away from zero.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Boundary comparisons.}
Conditioning off a smaller square induces a partition on its
perimeter, between free and wired in the stochastic order. This
proves monotonicity of both differences in the outer radius.
The estimates in (i) are
\cite[Theorem~1.6(ii),(iii) and Proposition~1.8]{duminil-copin-manolescu-2022}.
For positivity at radius one, take the tested edge from the origin
to the right. With that edge omitted, open only the edge from the
origin to the left. The tested endpoints are then joined only under
wiring. Thus the conditional opening probability increases strictly
from \(p/(p+q(1-p))\) to \(p\) on a pattern of positive free probability.
For all other patterns the increase is nonnegative, and changing
the law of the remaining bonds to wired can only increase the
expectation further. Part (i) now gives positivity at all required
radii.

For (ii) we use \cite[Proposition~2.9, (2.6)]{duminil-copin-manolescu-2022}
only for the free and wired laws on \(\Lambda_R\). This avoids dualizing
a partition with crossing blocks. Write \(P_\xi(w)\) for the probability
of an assignment \(w\) on the tested edges, with \(0,1\) denoting free
and wired boundary conditions. All these probabilities are positive.
The ratio \(P_\xi(w)/P_0(w)\) is the free conditional expectation of
\(q^{k_\xi-k_0}\) given \(w\), divided by its free expectation.
Here \(k_\xi\) counts components after the boundary identifications.
Opening an edge can decrease \(k_\xi\) only if it also decreases
\(k_0\). Thus the density is increasing. The conditional law of the
remaining edges is stochastically increasing in \(w\), by comparison
of the induced partitions, so the ratio is increasing too.

At the all-closed assignment its value is at least the wired-to-free
ratio there, by comparison on a decreasing event. At the all-open
assignment it is at most the wired-to-free ratio there. Both extremes
are within \(\varepsilon=(r/R)^{a'}\) of one for some \(a'>0\), by
the cited comparison. Summing over assignments, the relative error
for any pair of partitions is at most \(2\varepsilon/(1-\varepsilon)\).
Increase \(b_0\) and take \(0<a<a'\) to absorb the constant.
Average over the induced partitions, using finite exhaustion for the
plane. There is no restriction on \(R/L\).
In particular each plane cylinder probability is continuous in \(h\),
by uniform approximation by finite-volume probabilities.

\emph{The exponent in \eqref{eq:inputM}.}
For \(2<q<4\) put
\(\kappa=4\pi/\arccos(-\sqrt q/2)\) and
\(\iota=3\kappa/8-1<1\).
By \cite[Theorem~1]{pei-2026-torus},
\(\Delta(d,n)=(d/n)^{\iota+o(1)}\) as \(n/d\to\infty\),
uniformly in \(d\ge1\). Thus (i) gives \eqref{eq:inputM} with
any \(\iota<\gamma<1\), using the lower bound in (i) for bounded
ratios.

For \(q=4\) fix \(1/2<\gamma<1\). By
\cite[Theorem~1.1]{pei-2026-height}, for every sufficiently small
fixed \(\eta>0\),
\[
 \liminf_{n\to\infty}\Delta(\lfloor\eta n\rfloor,n)
 \ge c_*\sqrt\eta
\]
with \(c_*>0\) independent of \(\eta\).
Let \(c_1\) be the constant in
\(\Delta(md)\ge c_1\Delta(d)\Delta(d,md)\) from (i).
Fix an integer \(m\) large enough that \(\eta=1/m\) is admissible
and \(c_1c_*m^{\gamma-1/2}\ge2\). Taking \(n=md\) gives
\(\Delta(md)\ge m^{-\gamma}\Delta(d)\) for every \(d\ge d_0(m)\).
For \(d\ge d_0(m)\) iterate to the first \(m^kd\ge n\), then use
monotonicity to get
\(\Delta(n)\ge m^{-k\gamma}\Delta(d)\ge(d/(mn))^\gamma\Delta(d)\).
For smaller \(d\) start at \(d_0(m)\) if \(n\ge d_0(m)\) and
absorb the finitely many initial values by positivity. This is the
iteration of \cite[Lemma~3.1]{pei-2026-ac}.

Taking \(d=1\) gives \(n\Delta(n)\ge cn^{1-\gamma}\).
The bounds for \(g\) follow from \eqref{eq:inputM} and monotonicity.
For the decay of \(\Delta(n)/\Delta(d)\), combine (i) with (ii)
applied to \(\mathcal C_d\) when \(n\ge b_0d\), and use monotonicity
otherwise. The sums follow by inserting \eqref{eq:inputM} and summing
the powers \(-\gamma\) and \(1-2\gamma\), both greater than \(-1\).

\emph{The first exit.}
Write \([\delta,1-\delta]\) for the defining interval.
By critical rectangle crossing bounds, we may take \(\delta\) so
small that \(P_m(0)\in[2\delta,1-2\delta]\) for every \(m\)
\cite[Definition~1.2, Theorem~2.1 and Remark~2.13]{duminil-copin-manolescu-2022}.
Continuity for each fixed \(m\) gives \(L(h)\to\infty\) at zero.
The length decreases weakly along each ray by monotonicity of
\(P_m\), and is finite off criticality
\cite[p.~6]{duminil-copin-manolescu-2022}.

Since \(p'(s)=p(s)(1-p(s))\asymp1\), we have
\(\lvert p(h)-p_c\rvert\asymp |h|\). For \(s\ne0\) and \(m\le L(s)\)
apply this derivative conversion to the \(1\)-regular square at
scale \(m\). Then
\cite[Corollary~1.7, (1.19)]{duminil-copin-manolescu-2022} gives
\[
 P'_m(s)\asymp m^2\Delta_s(m)
      +\sum_{m<j\le L(s)} j\Delta_s(j)\Delta_s(m,j).
\]
The term at \(j=m\) is absorbed in the first term. By (i) this
derivative is at least \(cg(m)\). If \(L(s)\le Bm\), it is at most
\(C_Bg(m)\) by monotonicity of \(\Delta_s(j)\) and
\(\Delta_s(m,j)\le1\).

Now fix \(h\ne0\), \(m=L(h)\), \(t=|h|\) and \(\sigma=h/t\).
For \(0<u<t\) we have \(L(\sigma u)\ge m\), so the lower derivative
bound gives \(ctg(m)\le1\) by the mean value theorem. To allow for
jumps as in \cite[Remark~2.1]{pei-2026-ac}, set
\[
 u_*=\inf\{0<u\le t:L(\sigma u)\le Bm\}.
\]
For \(0<u<u_*\), crossing stability
\cite[Theorem~1.4, (1.9)]{duminil-copin-manolescu-2022} gives
\(\lvert P_m(\sigma u)-P_m(0)\rvert\le CB^{-\varepsilon'}\)
for some \(\varepsilon'>0\). The bound holds at \(u_*\) by continuity.
Take \(B\) so large that \(CB^{-\varepsilon'}<\delta/2\).
Since \(P_m(h)\) has exited the interval, \(u_*<t\) and
\[
 \delta/2\le |P_m(h)-P_m(\sigma u_*)|\le C_B t g(m),
\]
using \(m\le L(\sigma u)\le Bm\) on the open interval \((u_*,t)\).
Thus \(|h|g(L(h))\asymp1\) on both sides. The lower growth bound
in (iii) applied to the larger and smaller lengths gives
\(L(h)\asymp L(-h)\).

\emph{Plane covariances.}
For \(4\mid R\) the square is \(1/4\)-regular in the sense of
\cite[p.~5]{duminil-copin-manolescu-2022}. Translates of
\(\Lambda_{R/4}\) on the \(R/4\)-grid contained in \(\Lambda_R\)
cover it, and all corners lie on that grid. For each edge of
\(\Lambda_{R/2}\), the box of radius \(R/4\) about its lower or
left endpoint lies inside \(\Lambda_R\). The crossing covariance
therefore follows from
\cite[Theorem~1.6(i), (1.14)]{duminil-copin-manolescu-2022} and (i).

For the two-bond bound use
\cite[Lemma~5.3, (5.3)--(5.4), and Remark~5.5]{duminil-copin-manolescu-2022}
with the event that \(f\) is open in its radius-one box. Write \(k\)
for the distance of \(e\) from the boundary of this box.
For large \(j\) we have \(k\asymp j\) and
\[
 \operatorname{Cov}_h(\omega_e,\omega_f)\le
 \begin{cases}
 C\Delta_h(k)\Delta_h(1,k) & 2\le k\le 2L,\\
 C\Delta_h(L)\Delta_h(1,L)e^{-ck/L} & k>2L.
 \end{cases}
\]
Monotonicity lets us replace \(k\) by \(k\wedge L\) in both factors
of the first bound before using stability. By (i),
\(\Delta_h(1)\ge c\), and the product at \(k\wedge L\) is comparable to
\(\Delta(k\wedge L)^2\asymp\Delta(j\wedge L)^2\).
Here and in the second bound, changing a radius by a bounded
factor costs a constant by (iii). The exponential costs only a
constant for \(k\le2L\). Bounded separations use positivity at
fixed radii, and the lower bound is FKG.

\emph{Integration in the log odds.}
We give the limit argument of \cite[Lemma~4.2, Step~1]{pei-2026-ac}.
For \(h_1<h_2<0\), first differentiate the edge mean in a finite
free square with respect to \(s\). The weight is proportional to
\(e^{sN}\) times the critical weight, so the derivative is the sum
of the covariances with all bonds of the square.
Conditioning on \(\omega_f=0,1\) gives ordered boundary partitions
on the graph with \(f\) deleted, since the upper one identifies its
endpoints. Couple the laws in increasing order by
\cite[Proposition~2.6]{duminil-copin-manolescu-2022}. Explore the
open cluster of \(f\) in the upper configuration, testing the same
bonds with shared uniforms in both laws. The edges leaving that cluster are
closed in both, so the unexplored exterior can be sampled
identically by the spatial Markov property and free boundary.
A disagreement at \(e\) therefore requires a connection from \(f\)
to \(e\) in the upper configuration. The covariance is the probability
of disagreement times \(\Pr(\omega_f=1)\Pr(\omega_f=0)\), so it is
bounded by the unconditional connection probability. For
\(s\in[h_1,h_2]\), comparison with the plane at \(h_2\) and
subcritical one-arm decay bound this by \(Ce^{-c j}\), with
constants depending on \(h_2\)
\cite[pp.~4--5, (1.5)--(1.6)]{duminil-copin-manolescu-2022}.

Integrate first and then exhaust the plane, using dominated
convergence. This proves the identity below zero. Plane duality
gives the positive side, and continuity of \(v\) and monotone
convergence extend both identities to zero. Finally \(L\) is
locally bounded away from criticality, so the two-bond bound gives
local uniform summability there. Cylinder continuity implies
continuity of \(S\), hence \(v'=S\) there.
\end{proof}

\section{Growth on the real axis}\label{se:real}

The derivative of \(K_n^\xi\) measures the change in the mean number of
open edges. We first estimate the change per edge in the plane. To transfer the
estimate to the square, we need a boundary error smaller than the change
itself when \(n\) is large compared with \(L(h)\). We obtain the gain by
applying relative mixing to the centred number of open edges in a block.

Throughout this section \(r_*>0\) is sufficiently small for
Proposition~\ref{pr:input} to apply. All finite-volume bounds are uniform
in \(n\) and the partition \(\xi\).

\begin{lemma}[Plane estimates]
For \(0<|h|\le r_*\) and \(L=L(h)\),
\begin{equation}\label{eq:bulk}
  S(h)\asymp L^2\Delta(L)^2,
  \qquad
  \bigl|v(h)-\tfrac12\bigr|\asymp\Delta(L).
\end{equation}
\end{lemma}

\begin{proof}
For the upper bounds we follow \cite[\S~4]{pei-2026-ac}.
At distance \(j\) from a fixed edge there are \(O(j+1)\) edges.
The covariance estimate and the summation bounds of
Proposition~\ref{pr:input} give
\[
 S(h)\le C\left(1+\sum_{j=1}^{L}j\Delta(j)^2
            +\Delta(L)^2\sum_{j>L}j e^{-cj/L}\right)
       \le C L^2\Delta(L)^2.
\]
The constant includes the diagonal and the nearest edges, and
\(L\Delta(L)\to\infty\) as \(h\to0\).

For the reverse bound we compare many edges to a single crossing.
Put \(t=\lfloor L/4\rfloor\) and \(R=4t\), so \(L/2\le R\le L\)
after decreasing \(r_*\). Let \(H\) indicate a horizontal crossing
of \(\Lambda_R\) in the plane. With the four corners marked, this square is
\(1/4\)-regular at scale \(R\) in the sense of
\cite[p.~5, arXiv v1]{duminil-copin-manolescu-2022}.
Indeed the corners lie on \(t\mathbb Z^2\), and the translates of
\(\Lambda_t\) centred at \(t(i,j)\), \(-3\le i,j\le3\), cover the
square including all its edges. For each edge \(e\) of \(\Lambda_{R/2}\),
the box of radius \(t\) about its lower or left endpoint lies in
\(\Lambda_{3t}\). Thus by
\cite[Theorem~1.6(i),(iii), arXiv v1]{duminil-copin-manolescu-2022},
\[
  \operatorname{Cov}_{\phi_h}(\omega_e,H)
       \ge c\Delta_h(R)\ge c'\Delta(R).
\]
Let \(X\) count the open edges among the \(2R(R+1)\) edges of
\(\Lambda_{R/2}\). Summing, then using Cauchy--Schwarz and
\(\operatorname{Var}_{\phi_h}(H)\le1\), gives
\[
 cR^4\Delta(R)^2
 \le \operatorname{Cov}_{\phi_h}(X,H)^2
 \le \operatorname{Var}_{\phi_h}(X)
 \le 2R(R+1)S(h).
\]
The last inequality follows by FKG, since completing each covariance
row to the whole plane only increases its sum. As
\(\Delta(R)\ge\Delta(L)\), this proves the lower bound on \(S(h)\).

By the integral identity in Proposition~\ref{pr:input},
\[
  v(h)-\tfrac12=h\int_0^1 S(\rho h)\,d\rho.
\]
For \(0<\rho\le1\), monotonicity of crossing probabilities on the ray
from \(0\) to \(h\) gives \(M=L(\rho h)\ge L\). Now
\[
  c(M/L)^{2-\gamma}\le g(M)/g(L)\le (M/L)^2,
  \qquad g(M)/g(L)\asymp \rho^{-1}.
\]
In particular \(M/L\ge c\rho^{-1/2}\). Using the decay estimate
\(\Delta(M)\le C(L/M)^a\Delta(L)\), we obtain
\[
 S(\rho h)\asymp g(M)\Delta(M)
       \le C\rho^{a/2-1}\Delta(L)/|h|.
\]
This bound is integrable since \(a>0\). For \(1/2\le\rho\le1\)
we also have \(M\asymp L\), so \(\Delta(M)\asymp\Delta(L)\) by
monotonicity and (M). Hence \(S(\rho h)\asymp\Delta(L)/|h|\) on this
half of the interval, giving the matching lower bound. The change in
\(v\) has the sign of \(h\).
\end{proof}

\begin{lemma}[Boundary error]
Write \(D_n^\xi(h)=\mathbb E_{n,h}^\xi N-m_nv(h)\).
There exists \(b\in(0,1)\) such that, for \(0<|h|\le r_*\)
and \(L=L(h)\),
\begin{equation}\label{eq:boundary}
 \begin{aligned}
 |D_n^\xi(0)|&\le Cg(n),\\
 |D_n^\xi(h)|&\le C\bigl(g(n)+n^2\Delta(L)\bigr),\\
 |D_n^\xi(h)|&\le C(L/n)^b n^2\Delta(L) \qquad (n\ge L).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Assign each edge the larger distance \(d\) of its endpoints from
\(\partial B_n\). Each layer contains at most \(16(n+1)\) edges, since
there are at most \(4(n+1)\) choices of the endpoint at distance \(d\).
This includes the corners. For \(d=0\) bound the discrepancy of the two
edge probabilities by one. For \(d\ge1\), the box of radius \(d\) about
the chosen endpoint fits in \(B_n\). As in \cite[\S~4]{pei-2026-ac},
condition on the edges outside this box. The finite and plane probabilities
both lie between its free and wired values, by the spatial Markov property
and comparison of boundary conditions. Their difference in absolute value
is at most \(\Delta_h(d)\), by symmetry of the box. At criticality
this bound equals \(\Delta(d)\). For \(h\ne0\) monotonicity and
stability give \(\Delta_h(d)\le C\Delta(\min\{d,L\})\).
Summing the layers costs at most \(Cn(1+\sum_{d=1}^n\Delta(d))\le Cg(n)\)
at criticality, with an additional \(Cn^2\Delta(L)\) for layers
beyond \(L\) when \(h\ne0\).

For the last bound suppose \(n\ge L\). Assign each edge to its lower
or left endpoint and partition the vertices into tiles
\[
   \bigl(x+\{0,\ldots,L-1\}^2\bigr)\cap B_n,
   \qquad x\in L\mathbb Z^2\cap B_n.
\]
The edges assigned to a tile lie in \(\Lambda_L(x)\), even if their
other endpoints are in a neighbouring tile. There are at most \(2L^2\)
of them. Group the tiles by
\(k=\lfloor\operatorname{dist}(x,\partial B_n)/L\rfloor\).
For each \(k\) there are \(O(n/L)\) tiles, since a nearest side
restricts one coordinate of \(x\) to an interval of length \(L\).

Fix an integer \(k_0\ge b_0+2\). For \(k<k_0\) all assigned
edges have \(d\le(k_0+2)L\), so the layer estimate bounds their total
error by \(CnL\Delta(L)\). For \(k\ge k_0\), the box
\(\Lambda_{kL}(x)\) fits in \(B_n\). Let \(P,Q\) be the laws of the
assigned edges under the finite and plane measures, respectively, at
the same \(h\). By relative mixing
\cite[Proposition~2.9]{duminil-copin-manolescu-2022}, for every
configuration \(A\) of these edges,
\[
   |P(A)-Q(A)|\le C k^{-b} Q(A)
\]
with \(0<b<1\) smaller than the mixing exponent. Indeed, apply the
comparison with radii \(L\) and \((k-1)L\) to any two induced partitions
on \(\Lambda_{kL}(x)\), taking the plane side as reference. Average over
both partitions, first using a larger finite square for the plane and
then passing to the limit on the fixed edge set.

Let \(T\) count the assigned open edges. Subtracting the plane mean
before summing over configurations yields
\[
 \begin{aligned}
 \bigl|\mathbb E_P T-\mathbb E_Q T\bigr|
   &\le C k^{-b}\mathbb E_Q|T-\mathbb E_Q T|\\
   &\le C k^{-b}\bigl(2L^2 S(h)\bigr)^{1/2}
    \le C k^{-b} L^2\Delta(L).
 \end{aligned}
\]
Here we again used FKG to complete the covariance rows, followed by
\eqref{eq:bulk}. Summing the two contributions gives
\[
  |D_n^\xi(h)|
   \le C nL\Delta(L)\left(1+\sum_{1\le k\le n/L} k^{-b}\right)
   \le C (L/n)^b n^2\Delta(L).
\]
\end{proof}

\begin{proposition}[Real-axis estimates]\label{pr:real}
There are constants \(K_0,c,C>0\) such that for \(0<r\le r_*\)
with \(r g(n)\ge K_0\), and for either sign \(\sigma\in\{-1,1\}\),
\begin{equation}\label{eq:real}
   c\mathcal B_n(r)\le K_n^\xi(\sigma r)\le C\mathcal B_n(r).
\end{equation}
In particular, \(\log|G_n^\xi(z)|\le C\mathcal B_n(r)\) for \(|z|\le r\).
For all \(0<u\le r\le r_*\), without a lower bound on \(u g(n)\)
or \(r g(n)\),
\begin{equation}\label{eq:growth}
 c\,\frac ru\le \frac{\mathcal B_n(r)}{\mathcal B_n(u)}
       \le C\left(\frac ru\right)^\eta,
 \qquad \eta=\frac{2}{2-\gamma}<2 .
\end{equation}
\end{proposition}

\begin{proof}
Fix \(\sigma\) and set \(F(s)=K_n^\xi(\sigma s)\).
Differentiation of the finite partition sum gives
\[
 \begin{aligned}
  F'(s)
   &=\sigma\bigl(\mathbb E_{n,\sigma s}^\xi N
                  -\mathbb E_{n,0}^\xi N\bigr)\\
   &=\sigma m_n\bigl(v(\sigma s)-\tfrac12\bigr)
      +\sigma\bigl(D_n^\xi(\sigma s)-D_n^\xi(0)\bigr).
 \end{aligned}
\]
As \(F''(s)=\operatorname{Var}_{n,\sigma s}^\xi(N)\ge0\)
and \(F'(0)=0\), it suffices to bound \(F'\) on \([r/2,r]\).

Write \(\ell=\ell(r)\). On this interval,
\(g(L(\sigma s))\asymp 1/r\asymp g(\ell)\), whence
\(L(\sigma s)\asymp\ell\) by the lower growth bound on \(g\).
Moreover \(g(n)/g(\ell)\ge cK_0\). For \(K_0\) large enough this
rules out \(n\le\ell\) by the same lower growth bound. The upper
growth bound then gives \(n/\ell\ge c\sqrt{K_0}\), so we can ensure
\(n\ge L(\sigma s)\) throughout the interval.
By (M) and monotonicity, \(\Delta(L(\sigma s))\asymp\Delta(\ell)\).
Hence \eqref{eq:bulk} and the sign of the plane change give
\[
 \sigma m_n\bigl(v(\sigma s)-\tfrac12\bigr)\asymp n^2\Delta(\ell).
\]
The boundary estimate \eqref{eq:boundary} and
\(\Delta(n)\le C(\ell/n)^a\Delta(\ell)\) give
\[
  |D_n^\xi(\sigma s)|+|D_n^\xi(0)|
    \le C\bigl((\ell/n)^b+(\ell/n)^a\bigr)n^2\Delta(\ell).
\]
Increasing \(K_0\) makes this error at most half the plane term.
Thus \(F'(s)\asymp n^2\Delta(\ell)\) on \([r/2,r]\), uniformly in
the sign and the partition. Since \(F(0)=0\), convexity gives
\[
  \tfrac r2 F'(r/2)\le F(r)\le r F'(r).
\]
Now \(rn^2\Delta(\ell)=r g(\ell)\mathcal B_n(r)\asymp\mathcal B_n(r)\),
proving \eqref{eq:real}. For \(|z|\le r\), the triangle inequality
gives \(|G_n^\xi(z)|\le G_n^\xi(\operatorname{Re}z)\), and convexity
bounds \(K_n^\xi(\operatorname{Re}z)\) by the larger endpoint value.

Finally \(T=\ell(u)/\ell(r)\ge1\) by crossing monotonicity. We have
\[
  c T^{2-\gamma}\le\frac{g(\ell(u))}{g(\ell(r))}\le T^2,
  \qquad \frac{g(\ell(u))}{g(\ell(r))}\asymp\frac ru.
\]
Since \(\mathcal B_n(r)/\mathcal B_n(u)=T^2\), these inequalities
give \eqref{eq:growth}.
\end{proof}

\section{Counting zeros}\label{se:zeros}

The two signs in \eqref{eq:real} allow us to cancel the first harmonic
of the Poisson kernel. The resulting error is quadratic in the ratio of
radii, whereas the exponent in \eqref{eq:growth} is strictly less than
two. This gives a lower bound on the Jensen sum. Taking its difference
at two radii then bounds the number of zeros from below.

\begin{lemma}[Symmetrized Poisson bound]\label{le:poisson}
Let \(F\) be entire with \(F(0)=1\). For \(R>0\) put
\[
 J_F(R)=\sum_{\substack{F(w)=0\\ |w|\le R}}\log\frac{R}{|w|},
 \qquad M_F(R)=\log\max_{|z|\le R}|F(z)|,
\]
counting zeros with multiplicity. Then \(0\le J_F(R)\le M_F(R)\) and,
for \(0<r\le R/2\),
\[
 \frac{\log|F(r)|+\log|F(-r)|}{2}
 \le J_F(R)+C(r/R)^2 M_F(R)
\]
with an absolute constant \(C\) and the convention \(\log 0=-\infty\).
\end{lemma}

\begin{proof}
First suppose that \(F\) has no zero on \(|z|=R\). Write
\(u(\theta)=\log|F(Re^{i\theta})|\) and let brackets denote the average
over \(\theta\) in \([0,2\pi]\). Divide \(F\) by the factors
\(R(z-w)/(R^2-\overline w z)\) for its zeros inside the circle.
Each factor has modulus one on the circle and at most one inside.
The log modulus of the quotient is harmonic, with boundary values
\(u\) and value \(J_F(R)\) at the origin. Thus
\(\langle u\rangle=J_F(R)\) by the mean value property, giving the
first assertion and
\[
 \langle |u|\rangle=2\langle u^+\rangle-J_F(R)\le 2M_F(R).
\]
The harmonic function majorizes \(\log|F|\). By the Poisson formula,
its average at \(r\) and \(-r\) equals
\[
 \left\langle u(\theta)
 \left(1+2\sum_{k\ge1}(r/R)^{2k}\cos(2k\theta)\right)\right\rangle .
\]
Since \(r/R\le1/2\), the series contributes at most
\(C(r/R)^2\langle |u|\rangle\) in absolute value. This proves the
bound on such circles. For any other \(R\), take radii decreasing
to \(R\) that avoid the zeros, keeping \(r\) fixed. Continuity of
\(F\) gives continuity of \(M_F\). The sum \(J_F\) is locally finite
and continuous since each new term enters with value zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count} and its consequences]
Fix \(n\) and \(\xi\). Write \(G=G_n^\xi\), \(J=J_G\), \(M=M_G\),
\(\mathcal N=\mathcal N_n^\xi\) and \(\mathcal B=\mathcal B_n\).
The identity
\[
 G(z)=e^{-z\mathbb E_{n,0}^\xi N}\,Z_n^\xi(z)/Z_n^\xi(0)
\]
preserves all zeros and their multiplicities. For \(0<u<R\),
\begin{equation}\label{eq:jensen-difference}
 \mathcal N(u)\log(R/u)\le J(R)-J(u)
 \le\mathcal N(R)\log(R/u).
\end{equation}
Indeed, each zero in the closed \(u\)-disk contributes \(\log(R/u)\)
to the difference, and each remaining zero in the closed \(R\)-disk
contributes between zero and this amount.

Choose \(r_0\) so small that the estimates of Propositions~\ref{pr:input}
and~\ref{pr:real} hold up to \(2r_0\) in their respective ranges.
Since \(|G(z)|\le G(\operatorname{Re}z)\) and \(K_n^\xi\)
is convex, \eqref{eq:real} gives
\[
 M(s)\le C\mathcal B(s)
 \qquad\bigl(K_0/g(n)\le s\le 2r_0\bigr).
\]
For \(K_0/g(n)\le R\le r_0\), \eqref{eq:jensen-difference} and
\eqref{eq:growth} now give
\[
 \mathcal N(R)\log 2\le J(2R)\le C\mathcal B(2R)\le C'\mathcal B(R).
\]

For the lower bound take \(r=R/T\), where \(T\ge2\) and
\(r\ge K_0/g(n)\). By \eqref{eq:real}, Lemma~\ref{le:poisson}
and \eqref{eq:growth},
\[
 \begin{aligned}
 c\mathcal B(r)
 &\le \frac{K_n^\xi(r)+K_n^\xi(-r)}2\\
 &\le J(R)+C T^{-2}\mathcal B(R)
 \le J(R)+C' T^{\eta-2}\mathcal B(r).
 \end{aligned}
\]
The constants are uniform in \(T,n,\xi\) and \(R\). As \(\eta<2\),
we can fix \(T\) so that \(C'T^{\eta-2}\le c/2\).
Hence \(J(R)\ge(c/2)\mathcal B(r)\ge c_1\mathcal B(R)\) for a
constant \(c_1>0\).

A single zero close to the origin could give a large Jensen sum.
To limit the weight of each zero, we subtract the sum at a smaller
radius. Choose \(\varepsilon\in(0,1)\) so small
that, whenever \(\varepsilon R\ge K_0/g(n)\),
\[
 J(\varepsilon R)\le C\mathcal B(\varepsilon R)
 \le C'\varepsilon\mathcal B(R)\le (c_1/2)\mathcal B(R),
\]
using the lower growth bound in \eqref{eq:growth}. Taking
\(A\ge K_0\max\{T,\varepsilon^{-1}\}\) ensures both radius conditions
throughout \(A/g(n)\le R\le r_0\). By \eqref{eq:jensen-difference},
\[
 \mathcal N(R)\log(1/\varepsilon)
 \ge J(R)-J(\varepsilon R)\ge (c_1/2)\mathcal B(R).
\]

\emph{Annuli.}
For \(A/g(n)\le R/D<R\le r_0\), the disk bounds and
\eqref{eq:growth} give
\[
 (c-C'/D)\mathcal B(R)
 \le\mathcal N(R)-\mathcal N(R/D)\le C\mathcal B(R).
\]
This counts the zeros in \(R/D<|z|\le R\) and gives the claimed
comparison for any sufficiently large fixed \(D\).

\emph{Fixed indices.}
For \(H\ge A\) and \(s=H/g(n)\le r_0\), put \(d=\ell(s)\).
By Proposition~\ref{pr:input}, \(s g(d)\asymp 1\), so
\(g(n)/g(d)\asymp H\). If \(n<d\) we would have
\(g(n)/g(d)\le C(n/d)^{2-\gamma}\le C\).
Thus, enlarging \(A\) if necessary, we have \(n\ge d\) and
\[
 c(n/d)^{2-\gamma}\le g(n)/g(d)\le(n/d)^2.
\]
It follows that \(c'H\le\mathcal B(s)=(n/d)^2\le C'H^\eta\).
At \(H=A\) we get \(J(A/g(n))\le M(A/g(n))\le C_A\).
Each zero \(w\) in this disk satisfies
\(\log(A/(g(n)|w|))\le C_A\), so
\(\rho_n^\xi\ge A e^{-C_A}/g(n)\).
For the reverse bound the disk estimate gives
\(\mathcal N(H/g(n))\ge c''H\). Given an integer \(j\ge1\), choose
\(H_j\ge A\) with \(c''H_j\ge j\).
Whenever \(H_j/g(n)\le r_0\), the \(j\)th modulus, counted with
multiplicity, therefore lies between \(A e^{-C_A}/g(n)\) and
\(H_j/g(n)\).

Since \(g(n)\to\infty\), only finitely many sizes remain for each \(j\),
each with finitely many boundary partitions. For every \(n\ge1\),
write \(Z_n^\xi(z)=P(e^z)\). The polynomial \(P\) has degree \(m_n>0\)
and \(P(0),P(1)>0\). It has a nonzero root, whose logarithms give
infinitely many zeros in the \(z\)-plane, and none at the origin.
Thus each fixed index has a finite, positive modulus. Adjusting the
constants covers all sizes and partitions.
\end{proof}

\end{document}